\documentclass[11pt]{article}
\usepackage[a4paper,margin=1.00in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr,microtype,tikz}
\usepackage{booktabs}
\definecolor{ink}{RGB}{19,54,76}
\definecolor{accent}{RGB}{0,106,100}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Irreducibility of the pure condition for four-connected triangulations of the sphere}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{Q_G}

\newcommand{\degG}{\deg_G}
\newcommand{\code}[1]{\texttt{\small #1}}
\allowdisplaybreaks
\begin{document}
\noindent{\color{accent}\sffamily\small PROJECTIVE RIGIDITY \quad / \quad RESEARCH MANUSCRIPT}\par
\vspace{7pt}
{\raggedright\LARGE\bfseries\color{ink}Irreducibility of the pure condition for\\[3pt]
four-connected triangulations of the sphere\par}
\vspace{9pt}
\noindent{\small Contributed by Daniel Kanaan \quad$\cdot$\quad \href{https://github.com/cedredany-cyber}{cedredany-cyber}}\par
\begin{abstract}
Let $G$ be the graph of a finite simplicial triangulation of the sphere. We prove that if $G$ is four-connected, its three-dimensional pure condition is irreducible over $\mathbb C$, both in homogeneous coordinates and on the affine chart. This answers the spherical question in Section 7.5 of Nixon, Schulze and Whiteley. The key step is to let the ends of an edge coalesce. The first-order term is a four-point determinant times the pure condition of the contracted graph. If the original polynomial splits, one factor must be precisely that determinant up to a scalar. Two contractions give incompatible degree requirements. We retain multiplicities throughout and identify the zero set with the presence of an equilibrium stress, including at configurations of deficient span.
\end{abstract}

\section{The geometric question}
Imagine placing the vertices of a triangulated sphere anywhere in three-dimensional space and joining adjacent vertices by bars. Can one put nonzero tensions and compressions on the bars so that the forces balance at every joint? For a generic placement the answer is no. Special placements admit such a stress. Our question is whether several distinct polynomial factors can account for these exceptional placements.

White and Whiteley \cite[Sections 1--3]{WW} separate the contribution of the bars used to immobilize the framework from the determinant of its rigidity matrix. The remaining polynomial is the \emph{pure condition}. Nixon, Schulze and Whiteley \cite[Section 7.5]{NSW} conjectured that it is irreducible for every four-connected triangulation of the sphere. The conjecture occurs immediately after their Conjecture~1. That numbered conjecture concerns the plane. Here the sphere determines the graph, while the placements are free in projective three-space.

Let $K$ be a finite simplicial complex of dimension at most two with realization homeomorphic to $S^2$. Write $G=(V,E)$ for its simple graph and $n=|V|$. Four-connectivity means $n\ge5$ and connectivity after the deletion of any set of at most three vertices. The sphere specifies the combinatorics. In the polynomial calculation the points $p_i$ are independent rows of four variables. Put
\[
 R=\C[p_{ij}\mid i\in V,\ 0\le j<4],\qquad
 B=\C\big[ [ijkl]\mid i,j,k,l\in V\big]\subset R,
\]
where $[ijkl]$ is the determinant of the indicated rows in that order. We also use vectors as bracket arguments. By an affine chart we mean the simultaneous substitution $p_i=(1,x_i)$ with all $3n$ spatial coordinates independent.

\begin{theorem}\label{main}
If $G$ is four-connected, its pure condition $\Q$, defined in Section~\ref{normal}, is nonzero and irreducible in both $R$ and $B$. Its degree at $i$ is $\degG(i)-2$ and its total degree is $4n-12$. Its affine restriction is irreducible in $\C[x_{ik}]$. At any placement by nonzero complex representatives, $\Q$ vanishes exactly when the projective framework admits an equilibrium stress with a nonzero edge coefficient.
\end{theorem}

All polynomial identities use fixed orderings. The symbol $\doteq$ allows a constant sign. The quotient is taken before evaluating any realization. In particular we never pass to the square-free part of a determinant.

\paragraph{What irreducibility tells us.}
In the space of all complex affine placements the stressed frameworks form one irreducible hypersurface, with multiplicity one. This does not imply that the real points form a connected set or that every stressed placement has only one independent stress. For instance, if all affine points coincide then every edge weighting satisfies force balance.

\paragraph{Why two contractions?}
Bringing the ends of a safe edge together makes the polynomial vanish. Its first derivative carries more information. When the ends $u,v$ meet, a four-point determinant records the direction of approach together with the two common neighbors of the edge. The rest of the derivative comes from a smaller triangulation. By induction the smaller polynomial cannot split. This leaves just one candidate for the factor lost at the collision. Repeating the argument at a second edge makes the two candidates compete for the same two factors.

The graph-theoretic input is known \cite{AFMT}. The step specific to the present proof is to recover a factor of the \emph{original} polynomial from a coefficient after specialization. Section~\ref{collisionsec} proves that step. Subsection~\ref{worked} shows it on the pentagonal bipyramid. The octahedron starts the induction. Section~\ref{geometry} returns to the forces at a joint and explains why the argument also works when the points fail to span the ambient space.

\section{Normalization by six rows}\label{normal}
The following elementary facts about triangulated surfaces will be used. The link of a vertex in a triangulated closed surface is a circle, and each edge has two incident faces. Indeed a transverse section at an interior edge point has two sides, and a small punctured vertex star retracts onto its link, a connected finite graph of degree two. Counting edge incidences and using Euler's formula gives $|E|=3n-6$. In a four-connected triangulation every three-cycle bounds a face, since vertices on both sides would be separated by that cycle. Consequently all vertex links are induced cycles, every adjacent pair has exactly two common neighbors, and there is no $K_4$ for $n>4$. For the last assertion the four triangular faces of a $K_4$ would already form a closed sphere.

\subsection{The quotient exists as a polynomial}
Give the $4n$ columns labels $(i,k)$. The graph matrix $A$ has one row for each vertex and one for each edge. On a column of unknowns $(L_i)_{i\in V}$, with each $L_i$ a four-component covector, its rows act by
\[
 L_i(p_i), \qquad L_i(p_j)+L_j(p_i) \quad (ij\in E).
\]
A nontrivial relation on these rows gives a stress when every $p_i$ is nonzero. On the affine chart each vertex row eliminates one coordinate of $L_i$ (Section~\ref{geometry}). Here and below covectors act by the bilinear pairing, without complex conjugation. There are $4n-6$ rows. A tie row acts by $L_{a_s}(y_s)$ at a vertex $a_s$ and exterior point $y_s$. Stack six tie rows $U$ above $A$ to form the square matrix $M$.

Let $W$ be the $4n$ by six matrix of trivial motions. Its column $kl$, $k<l$, gives at vertex $i$ the covector whose value on $y$ is $p_{ik}y_l-p_{il}y_k$. Thus $AW=0$ and $UW$ has rows $p_{a_s}\wedge y_s$ in lexicographic coordinates. Write $T=\det(UW)$. A zero of the stacked determinant could come from a bad choice of ties. The next proposition isolates exactly this ambiguity.
\begin{proposition}\label{quot}
There is a unique polynomial $\Q\in R$ such that for every six-row matrix $U$,
\begin{equation}\label{div}
 \det\begin{pmatrix}U\\ A\end{pmatrix}=\det(UW)\Q .
\end{equation}
This holds for arbitrary polynomial entries of $U$, in particular for ties with independent coordinates.
\end{proposition}
\begin{proof}
Over the fraction field, $W$ has rank six. Indeed, take four distinct vertices and tie each earlier member of each of the six pairs to the later one. Then $UW$ is the second compound of their four-row matrix $P$, with determinant $(\det P)^3$. The compound identity follows on triangular matrices by multiplying all six diagonal pairs, hence on all complex matrices by similarity and triangularization, and then as a polynomial identity.

Complete $W$ to an invertible matrix $(W\ Z)$ over the fraction field. The identity
\[
  \begin{pmatrix}U\\ A\end{pmatrix}(W\ Z)
  =\begin{pmatrix}UW&UZ\\0&AZ\end{pmatrix}
\]
gives the same quotient $\det(AZ)/\det(W\ Z)$ for every $U$ with $T\ne0$. Taking determinants gives \eqref{div} even if $T=0$. One admissible choice already proves uniqueness.

It remains to show that the quotient is polynomial. Its reduced denominator divides the cube of every four-vertex bracket by the preceding choices. Distinct generic maximal minors on different four-sets are nonassociate irreducibles, so the denominator is a unit. For clarity, a generic determinant is irreducible by expansion along its first row. Its coefficients are relatively prime by induction on the size, since two different cofactors are nonassociate generic determinants. Primitivity and linearity over the fraction field finish the induction. There are at least two four-sets here.
\end{proof}
The same construction works for the six-vertex base case. The ties used to clear denominators are substitutions into a universal identity. The exterior points in the definition may equally well be independent. Equation~\eqref{div} and the existence of a nonzero $T$ identify the quotient with the pure condition in \cite[p.~489]{WW} in projective coordinates. Section~\ref{geometry} checks the affine convention directly.

\subsection{Weights and brackets}
Scale $p_i$ by $\lambda$ and then multiply the four columns at $i$ by $\lambda$. Its vertex row acquires $\lambda^2$ and every incident edge row acquires $\lambda$. The factors on the tie rows cancel the corresponding factors of $T$, and the column operation contributes $\lambda^4$. Cancelling in the polynomial identity gives weight $\degG(i)-2$. Summing gives $4n-12$.

For a common right multiplication $p_i\mapsto p_iH$, transform the exterior points in the same way. The determinant of $M$ acquires $(\det H)^n$, and $T$ acquires $(\det H)^3$. Thus
\begin{equation}\label{cov}
 \Q(pH)=(\det H)^{n-3}\Q(p).
\end{equation}
Cancellation is performed for indeterminate $H$, so the resulting identity includes singular $H$.

Here is a short proof of bracket membership. Put $k=n-3$, $D=\det H$, and apply $\det(\partial/\partial H)^k$ to \eqref{cov} at $H=0$. On the right the scalar multiplying $\Q$ is $\sum_\alpha \alpha! c_\alpha^2>0$, where $D^k=\sum c_\alpha H^\alpha$ has integer coefficients. On the left expand each monomial of $\Q(pH)$ as a product of linear forms $(p_iH)_j$. Each determinant of derivatives assigns its four column derivatives to four distinct factors, one for each column. For a fixed assignment the alternating sum over the row indices is exactly the bracket of those four $p_i$. Iteration gives a sum of products of brackets. This proves $\Q\in B$ directly.

\subsection{What can go wrong at a separating triangle}
Consider two tetrahedra glued along $012$, with opposite vertices $3$ and $4$. Their boundary graph is a triangular bipyramid. The preceding determinant construction only needs the row count and at least five vertices, so it still applies. Take the frame $0123$ and choose all six ties on it. Put the four frame vertices first and the four columns at $4$ last. The lower right block has rows $p_4,p_0,p_1,p_2$ from the new vertex and its three bars. The upper right block is zero. Consequently
\[
 Q_G \doteq [0123]\,[0124].
\]
Indeed, for the tetrahedron alone the standard frame gives a triangular elimination with unit pivots. Changing that frame by $H$ multiplies the tied determinant by $(\det H)^4$ and the tie factor by $(\det H)^3$. Thus the first block contributes $[0123]$ after cancellation. The calculation on invertible frames extends by polynomial identity. Either tetrahedron can flatten while the other stays full-dimensional. Deleting the three common vertices disconnects this graph.

\section{Two contractions}
Call an edge safe if it belongs to no induced four-cycle. A four-cycle is induced when its two diagonals are absent.

\paragraph{Known bound.}
Choose an outer face to view the sphere triangulation as a plane triangulation. Let $E_4$ be the edges whose contraction preserves four-connectivity and $V_{\ge5}$ the vertices of degree at least five. Abe, Furuya, Mukae and Tsuchiya \cite[Theorem~1 and Lemma~2, p.~4]{AFMT} prove for $n\ge7$ that
\[
 |E_4|\ \ge\ |V_{\ge5}|+2
\]
and characterize the edges outside $E_4$ by membership in a separating four-cycle. Here an induced quadrilateral has vertices on both sides, since an empty side would need a diagonal. Conversely a diagonal splits one side into two facial triangles, since every three-cycle is facial. The other diagonal is impossible since it would give a $K_4$. The vertices on the other side form a connected set if nonempty. Indeed, in a triangulated disc with no interior chord of the boundary, successive triangles along a dual path share an interior vertex. Thus a separating quadrilateral has no diagonal. This identifies safe edges with $E_4$. We give a self-contained proof of the weaker statement needed below.

\begin{lemma}\label{safe}
For $n\ge7$ there are two distinct safe edges. Contracting either and removing the duplicated edges gives a four-connected triangulation of the sphere.
\end{lemma}
\begin{proof}
\emph{Why a safe edge can be contracted.} First consider contraction of a safe edge $uv$, with common neighbors $a,b$. The two triangles incident to $uv$ give precisely the two pairs of duplicated edges. The closed stars of $u$ and $v$ together form a disc with boundary consisting of the two remaining link paths from $a$ to $b$. Their interiors are disjoint because there are no other common neighbors. Replacing the disc by the cone on its boundary realizes the contraction as a simple sphere triangulation.

Write $w$ for the merged vertex. We use the following elementary cut fact.

In a simple sphere triangulation with at least four vertices, a minimal cut of size at most three must be a triangle. Indeed, each member $x$ of a minimal cut has a neighbor in every remaining component, by minimality. Its cyclic link has to be disconnected by the other members. Thus at least two other members are required and both must be adjacent to $x$. Applying this at each member proves the assertion. A facial triangle cannot be a cut, since removing the other two consecutive vertices from the link of one vertex leaves that link connected.

It therefore suffices to check that no new nonfacial triangle through $w$ appears. Two adjacent boundary vertices which share $u$ or share $v$ were consecutive in that link, hence consecutive on the boundary. The only other possibility is an edge $xy$ from an exclusive neighbor of $u$ to an exclusive neighbor of $v$. Then $uxyv$ is an induced four-cycle, excluded by safety. A triangle avoiding $w$ still bounds its original face. This proves the contraction claim.

\emph{Finding two edges at a vertex of degree four.} If $z$ has degree four, let its link be $abcd$ in cyclic order. An induced four-cycle through $za$ must use $zc$ as its other edge at $z$, with the opposite vertex $x$ outside the star joined to $a$ and $c$. The same statement holds for $zc$. Unless both of these edges are safe, such an $x$ exists. Similarly, unless both $zb,zd$ are safe there is an outside vertex $y$ joining $b$ and $d$. In the complementary disc the paths $axc$ and $byd$ must meet by separation of alternating boundary endpoints. Thus $x=y$. The four triangular cycles incident to $x$ along the rim are faces and fill the complementary disc. This forces $n=6$, a contradiction.

\emph{Minimum degree at least five.} If there is no induced four-cycle, any two edges work. Otherwise choose a side of an induced four-cycle with as few interior vertices as possible, ranging over both sides of all such cycles. Both sides have an interior vertex, since an empty quadrilateral would require a diagonal. Let $S$ be the set of interior vertices of the chosen disc.

Every edge with both ends in $S$ is safe. Indeed an induced four-cycle containing this edge lies in the closed disc, because each of its two other vertices is adjacent to one of the endpoints, and edges between rim vertices are rim edges. The side away from the exterior has its interior in $S$ and excludes both endpoints, contradicting minimality. Finally every member of $S$ has an interior neighbor by the degree bound. If no member has two such neighbors, both ends of any interior edge are adjacent to all four rim vertices. With two consecutive rim vertices this gives a forbidden $K_4$. This proves the lemma.
\end{proof}

\section{The coefficient at a collision}\label{collisionsec}
Let $uv$ be safe and $a,b$ its two common neighbors. Retain the name $u$ for the contracted vertex of $G'=G/uv$. Write $p_u=U$, and replace $p_v$ by $U+tV$, with $V$ a fresh four-vector. All other vectors stay independent. The letters $U,V$ in this section denote vectors, not a tie matrix or vertex set.

\begin{lemma}\label{collision}
Under this substitution one has
\[
  \Q\big|_{p_v=U+tV}=\pm t[U,V,p_a,p_b]\,Q_{G'}+O(t^2)
\]
as a polynomial congruence modulo $t^2$. The polynomial $Q_{G'}$ uses $U$ at the merged vertex and is independent of $V$.
\end{lemma}
\begin{proof}
Use six ties on surviving vertices, with nonzero determinant $T$ for $G'$. They can be chosen using four surviving vertices as in Proposition~\ref{quot}. In the unknowns put $L_v=L_u+Z$. This has determinant one. Denote the two vertex equations by $r_u,r_v$ and the edge equation by $r_{uv}$. Replace $r_v$ by $r_v+r_u-r_{uv}$. The cancellation can be seen before taking any determinant,
\[
 (L_u+Z)(U+tV)+L_u(U)
 -\bigl(L_u(U+tV)+(L_u+Z)(U)\bigr)=tZ(V).
\]
Extract $t$ and set $t=0$ in the remaining determinant.

Subtract $2r_u$ from $r_{uv}$, leaving $Z(U)$. Subtract the $ua$ row from $va$ and the $ub$ row from $vb$, leaving $Z(p_a)$ and $Z(p_b)$. These four rows, including the extracted row, occupy only the four columns of $Z$. In the complementary columns all surviving equations are exactly those for $G'$ with the same ties. Expansion on the four rows gives the bracket times $TQ_{G'}$, up to sign. Since $T$ has no $t$ and is a nonzero polynomial, cancellation proves the assertion.
\end{proof}

\begin{lemma}\label{force}
Assume that $Q_{G'}$ is irreducible. If $\Q=F_1F_2$ is a product of two nonunits, one factor is a nonzero scalar multiple of $[p_u,p_v,p_a,p_b]$.
\end{lemma}
\begin{proof}
\emph{Which factor disappears?} Each factor is multihomogeneous. In any one grading, lowest and highest nonzero degrees add in a product over a domain. Their equality for the product forces equality in each factor. In particular both have positive total degree.

Let $F_i^{(k)}$ denote the coefficient of $t^k$ after the collision substitution. By Lemma~\ref{collision}, the product has order exactly one. Precisely one factor, say $F_1$, has zero constant coefficient. With $D=[U,V,p_a,p_b]$ we have
\[
 F_1^{(1)}F_2^{(0)}=\pm D\,Q_{G'}.
\]
\emph{Where does the bracket go?} The nonzero $F_2^{(0)}$ retains its positive total degree under identification of the two vertices. It is independent of $V$, so $D$ cannot divide it. The generic determinant $D$ is prime, so write $F_1^{(1)}=DH$. Cancellation gives $H F_2^{(0)}=\pm Q_{G'}$. The latter is irreducible even after adjoining $V$, while $F_2^{(0)}$ is a nonunit. Thus $H$ is a nonzero scalar. A repeated factor vanishing on the diagonal would already have forced order at least two.

\emph{Why does this determine the whole factor?} Suppose $F_1$ has degrees $r,s$ at $u,v$. Both are positive, since a nonzero polynomial omitting either vector cannot vanish identically on the diagonal. Scaling $U,V$ together shows $r+s=2$ by comparison with $D$. Thus $r=s=1$. Linearity in the second vector identifies $F_1^{(1)}$ with $F_1$ at $p_u=U,p_v=V$, giving the assertion.
\end{proof}

\section{The octahedral base and induction}
Four-connectivity implies minimum degree at least four, since deleting the neighbors of a vertex of smaller degree would isolate it. This bound and $|E|=3n-6$ give $n\ge6$. At equality all degrees are four. The complement is a perfect matching, so the graph is the octahedron. Label its nonedges $01,23,45$.

\begin{lemma}\label{oct}
The octahedral pure condition is irreducible over $\C$.
\end{lemma}
\begin{proof}
First put $p_0,\dots,p_3$ equal to the four standard rows and write $p_4=y$, $p_5=z$. Use the six ties $L_i(e_j)=0$ for $0\le i<j\le3$, whose bivector determinant is one. The four vertex equations and the four edges among these first four vertices, together with the ties, eliminate all their covector entries except $s=L_1(e_0)$ and $t=L_3(e_2)$. Every pivot is a unit. The four incident edges for each of $4,5$ then give
\[
 L_4=(0,-s y_0,0,-t y_2),\qquad
 L_5=(0,-s z_0,0,-t z_2).
\]
Their two vertex equations leave the system
\[
  \begin{pmatrix} y_0y_1&y_2y_3\\ z_0z_1&z_2z_3 \end{pmatrix}
  \binom{s}{t}=0.
\]
Only this two-by-two determinant remains, up to sign,
\[
 f=y_0y_1 z_2z_3-y_2y_3 z_0z_1 .
\]
This polynomial is primitive and linear in $y_0$, hence irreducible. To return to the original coordinates localize at $\Delta=[0123]$. The change $p_4=yP$, $p_5=zP$, where $P$ has the first four rows, is invertible there. Equation~\eqref{cov} gives $\Q=\pm\Delta^3 f$ in these coordinates. Irreducibility of $f$ persists after adjoining the frame entries and inverting $\Delta$.

A nontrivial factorization before localization would thus imply $\Delta\mid\Q$. Permuting the three opposite pairs preserves $\Q$ up to sign by the determinant construction. Hence all three distinct frame brackets obtained by taking two pairs would divide $\Q$. Their product has degree twelve, the full degree, so $\Q$ would be a scalar multiple of that product. In the standard frame this would make $f$ divisible by $y_0z_1-y_1z_0$, contrary to its irreducibility. The determinant is nonzero by the displayed calculation.

\smallskip
\noindent\emph{Reading the base case.} In the frame chart, $f=0$ says that the two remaining equations in $s,t$ fail to be independent. For instance, take $y=(1,1,1,1)$ and $z=(2,3,1,r)$. Then $f=r-6$, so the stress occurs at $r=6$, with a simple zero. The localization argument above is what rules out an additional factor invisible on this chart.
\end{proof}

\subsection{The first induction step in pictures}\label{worked}
Take a pentagon $01234$ and cone its rim from two nonadjacent poles $a,b$, one on each side. The graph is four-connected. If both poles are removed, the rim loses at most one vertex. If a pole survives, every remaining rim vertex is adjacent to it, and at least one rim vertex survives. Contracting any rim edge leaves a square with two poles, hence an octahedron.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,every node/.style={font=\small}]
\foreach \x/\title in {0/{original rim},4.65/{merge $1$ into $0$},9.3/{merge $2$ into $3$}}{
  \node[text=ink] at (\x,1.52) {\title};
}
\foreach \i in {0,...,4} {
  \coordinate (p\i) at ({90-72*\i}:1.15);
}
\draw[ink] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
\draw[accent,line width=2.3pt] (p0)--(p1) (p2)--(p3);
\foreach \i in {0,...,4} \node[fill=white,circle,inner sep=1.6pt,draw=ink] at (p\i) {$\i$};
\foreach \x/\i/\j/\k/\l in {4.65/0/2/3/4,9.3/0/1/3/4}{
 \begin{scope}[xshift=\x cm]
 \draw[ink] (0,1.1)--(1.1,0)--(0,-1.1)--(-1.1,0)--cycle;
 \foreach \angle/\lab in {90/\i,0/\j,270/\k,180/\l}
 \node[fill=white,circle,inner sep=1.6pt,draw=ink] at (\angle:1.1) {$\lab$};
 \end{scope}}
\node at (0,-1.8) {$\deg Q_G=16$};
\node at (4.65,-1.8) {$[01ab]$};
\node at (9.3,-1.8) {$[23ab]$};
\end{tikzpicture}

\small Each drawing shows only the rim. Join both poles to every displayed vertex.\\
The brackets below the squares are the factors forced by a hypothetical split.
\end{center}

Suppose $Q_G=F_1F_2$ with both factors nonunits. The first square forces one factor to be proportional to $[01ab]$. The second forces one to be proportional to $[23ab]$. The first bracket involves vertex $0$ and the second does not, so they cannot describe the same factor. Together they account for degree eight. Where could the other eight degrees go? Each application of Lemma~\ref{force} determined an \emph{entire} factor, so there is no room for them.

\paragraph{Checking the prediction by hand.}
Set $(p_a,p_b,p_0,p_3)=(e_0,e_1,e_2,e_3)$ and take
\[
 p_1=(1,2,1,4),\qquad p_2=(2,3,1,7),\qquad p_4=(1,1,1,1).
\]
In each experiment change only the indicated point. The opposite pairs after contraction are $(a,b)$, $(0,3)$ and $(j,4)$, where $j$ is the surviving member of $\{1,2\}$. With $y=p_j$ and $z=p_4$, the octahedral formula reduces to $y_0y_1-y_2y_3$. The directional bracket in Lemma~\ref{collision} has absolute value one in both cases.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Substitution & $j$ & $y_0y_1-y_2y_3$ & Absolute linear coefficient\\
\midrule
$p_1=e_2+t e_3$ & 2 & $2\cdot3-1\cdot7=-1$ & 1\\
$p_2=e_3+t e_2$ & 1 & $1\cdot2-1\cdot4=-2$ & 2\\
\bottomrule
\end{tabular}
\end{center}
As a direct check, use the six ties of the standard frame, vertex order $a,b,0,1,2,3,4$, then the rim edges in cyclic order starting at $01$, then the spokes from $a$ and from $b$ in increasing order. The stacked determinants at $t=-1,0,1$ are $(-2,0,0)$ and $(-18,0,-14)$. The moving vertex has weight two. Half the difference of the outer values therefore gives the exact linear coefficient. This checks two specializations. The argument for every placement uses the polynomial identity.

\subsection{The general induction}
\begin{proof}[Proof of the irreducibility assertion of Theorem~\ref{main}]
Induct on $n$, starting with Lemma~\ref{oct}. For $n\ge7$ use Lemma~\ref{safe}. The contracted polynomials are irreducible by induction and either collision proves $\Q\ne0$. For a putative split $\Q=F_1F_2$ into two nonunits, each contraction selects a factor as in Lemma~\ref{force}. 

Why are the two brackets nonassociate even when the edges share a vertex? The four vertices of each bracket induce a complete graph minus one edge, and its two degree-three vertices recover the contracted edge. Distinct edges therefore have different four-sets, detected by the vertex degrees of the brackets. Thus one selection is $F_1$ and the other is $F_2$. This gives $\deg\Q=8$, whereas $4n-12>8$. This rules out every split. A factorization in $B$ gives one in $R$, and a factor that is a unit in $R$ is a nonzero complex scalar, also a unit in $B$.
\end{proof}

\section{Realizations and the affine chart}\label{geometry}
For nonzero representatives a projective equilibrium stress is a relation on the graph rows with a nonzero edge coefficient. Equivalently there are edge weights $\omega_{ij}=\omega_{ji}$, not all zero, and scalars $\lambda_i$ satisfying
\[
  \lambda_i p_i+\sum_{j\sim i}\omega_{ij}p_j=0\qquad(i\in V).
\]
This follows by reading the relation blockwise. A dependence supported on vertex rows alone is impossible, as their nonzero blocks are disjoint.

\begin{proof}[Proof of the stress assertion]
If the graph rows are independent, extend them to a basis by six coordinate rows. This works by successively picking a standard basis vector outside the current span. Each such row is a permissible matrix row for a tie, choosing one vertex and one coordinate vector. The resulting determinant is nonzero, so \eqref{div} implies $\Q(p)\ne0$.

Conversely, if $\Q(p)\ne0$, some bracket is nonzero. Indeed $\Q$ belongs to $B$ and has zero constant term by its positive degree. At a configuration with all brackets zero, evaluation on $B$ agrees with evaluation at the origin. Take the six pairs of four independent rows as in Proposition~\ref{quot}. The corresponding $T$ is nonzero, so the stacked matrix is invertible. Its graph rows are independent. This proves both implications without dividing at a singular specialization.
\end{proof}

For $p_i=(1,x_i)$ the first coordinate of the equilibrium equation fixes $\lambda_i=-\sum_j\omega_{ij}$. The other three coordinates become the ordinary balance equations $\sum_j\omega_{ij}(x_j-x_i)=0$. On the motion side the vertex rows eliminate the first component of $L_i$, giving $L_i=(-u_i\cdot x_i,u_i)$. Thus
\[
 L_i(p_j)+L_j(p_i)=-(x_i-x_j)\cdot(u_i-u_j).
\]
Tie rows reduce in the same way with exterior velocity zero. The elimination has unit pivots and hence preserves the affine tied determinant up to sign. This verifies the convention of \cite{WW}. A useful sign check is a uniform translation. If $u_i=u_j$, the expression vanishes for every bar.

\begin{proof}[Proof of the affine assertion]
Put $S=\C[x_{ik}]$ and let $\pi:R\to S$ set the leading coordinate $h_i$ of each point to one and its other coordinates $z_{ik}$ to $x_{ik}$. In the fraction field of $R$ use the substitution $\nu(x_{ik})=z_{ik}/h_i$. For $F=\pi(\Q)$, multihomogeneity gives
\[
 \Q=H\nu(F),\qquad H=\prod_i h_i^{\degG(i)-2},\qquad\pi(H)=1.
\]
Thus $F$ is nonzero. It is a nonunit because all identical affine points make all brackets vanish.

For every $f\in S$ there are $A,B\in R$ with $\pi(A)=f$, $\pi(B)=1$ and $A=B\nu(f)$. Clear the denominators with a monomial in the $h_i$. If $F=fg$, take such pairs $(A,B)$ and $(C,D)$ for $f,g$. Then $\Q BD=HAC$. The prime $\Q$ cannot divide $H$, as applying $\pi$ would make $F$ a unit. Thus $\Q$ divides $A$ or $C$, and $F$ divides $f$ or $g$. Cancellation in $S$ makes the other factor a unit. This completes the proof of Theorem~\ref{main}.
\end{proof}

\subsection{Multiplicity and the choice of ties}
Adjoin the $24$ independent exterior coordinates to $R$. Irreducibility of $\Q$ persists since the quotient by its ideal remains a domain. Any polynomial $Z$ in the enlarged ring satisfying $\det M=TZ$ for one nonzero polynomial $T$ equals $\Q$. In particular no hidden exterior variable survives division. For each prime $f$ and nondegenerate generic tie pattern,
\[
 \operatorname{ord}_f(\det M)=\operatorname{ord}_f(T)+
 \begin{cases}1& f\text{ is associated to }\Q,\\0&\text{otherwise.}\end{cases}
\]
The condition is the full polynomial quotient. A criterion for the zero set alone would allow powers and would lose this information.

\section{Formal verification and scope}
The proof above is self-contained. In the formal development, the input to \code{Spectre.result21} includes a homeomorphism of the finite barycentric realization with the unit two-sphere, four-connectivity, $n\ge5$ and an enumeration of the simple edges. The enumeration is constructed separately by \code{listing19}. Lean derives a combinatorial rotation system from the topological data. The homeomorphism is a hypothesis.

\begin{center}\small
\begin{tabular}{@{}p{0.40\linewidth}p{0.54\linewidth}@{}}
\hline
Mathematical step & Selected declarations in namespace \code{Spectre}\\
\hline
Topological input & \code{bridge19}, \code{sphere19}\\
Contraction and collision & \code{two\_contractions}, \code{force\_left}, \code{two\_charts}\\
Octahedral base & \code{octForm\_irreducible}, \code{oct\_irred15}\\
Weights and bracket membership & \code{scale21}, \code{covariance18}, \code{member18}\\
Quotient and multiplicities & \code{identify20}, \code{genericOrder17}\\
Stresses and completion & \code{complete21}, \code{stressRows21}, \code{stress21}\\
Affine specialization & \code{normalize21}, \code{affinePrime21}\\
Combined statement & \code{result21}\\
\hline
\end{tabular}
\end{center}

\paragraph{What the comparison covers.}
The single comparison target \code{Spectre.result21} gives one polynomial in the concrete bracket subalgebra, the tied determinant identity, uniqueness of the generic quotient, both homogeneous irreducibility assertions, total degree, affine irreducibility and the two stress equivalences. The affine predicate uses the lifts $(1,x_i)$. The blockwise translation to ordinary force balance appears in Section~\ref{geometry}. Vertex weights and prime multiplicities have separate formal lemmas. The arbitrary-row formulation of Proposition~\ref{quot}, the separating-triangle illustration and the worked numerical example are part of the exposition, outside the comparison target.

\paragraph{Verification record.}
The Lean 4.37.1 port with Mathlib compiled locally. The independent statement file contains one intentional proof hole. The solution does not import it. The audit of 638 declarations in the proof development reported only subsets of \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The main theorem uses all three. The \href{https://github.com/cedredany-cyber/Spectre3D-Lean/tree/049f35af0d1b3241c217f1dc1ea64d29a39a1f69}{standalone Lean repository (commit \code{049f35af0d1b})} contains the same 184 Lean files as the original revision \code{61840113e241} that passed Palomar's mechanical check of \code{Spectre.result21} on 3 January 2027 with \code{comparator.json}. That report applies to the original revision. These checks concern the formal definitions. They do not establish priority or certify the prose.

\paragraph{Contribution and use of AI.}
Daniel Kanaan selected the problem, directed the investigation and requested checks. OpenAI's ChatGPT and Codex developed the arguments, drafted the paper, wrote Lean proofs and performed literature and computational checks. The manuscript is AI-generated. No human authorship, human peer review or priority is claimed.

\end{document}